\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Short free pairs of positive words and finitely generated kernels of nilpotent quotients},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Tor}{\mathcal I}
\newcommand{\J}{\mathcal J}
\DeclareMathOperator{\Aff}{Aff}
\newcommand{\level}[2]{E_{#1}(#2)}
\DeclareMathOperator{\IA}{IA}
\DeclareMathOperator{\Aut}{Aut}

\begin{document}

\title[Short free pairs of positive words]{Short free pairs of positive words and finitely generated kernels of nilpotent quotients}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 28, 2026}
\thanks{\textbf{AI disclosure.} The mathematical arguments, all proofs and the text of this paper were generated by AI under the contributor's supervision.
The first arguments on elementary amenable quotients and central factors came from an earlier AI-assisted draft.
Anthropic's Claude obtained the uniform bounds and Theorem~\ref{th:kernel} and wrote the first manuscript.
OpenAI Codex reviewed and revised the proofs and references, established the prescribed forms of the pairs and the sharp growth bounds, and wrote the accompanying Lean proofs.
The scope of the formal verification is specified at the end of the paper.
The proofs have not been independently refereed.}

\begin{abstract}
    Let $G$ be a finitely generated group and let $A$ be any subset generating $G$ as a group.
    If the commutator subgroup of $G$ is not finitely generated, we prove that $a,a^2b$ freely generate a free semigroup for suitable $a,b\in A$.
    For symmetric $A$ one can take $a,ab$.
    The length bounds are sharp.
    For finite $A$ the optimal lower bounds for the exponential growth rate of positive words are the positive root of $x^3-x^2-1$ and, in the symmetric case, the golden ratio.
    If $G$ is elementary amenable and not virtually nilpotent, a free pair of positive words has length bounded in terms of $G$ alone.
    Consequently a finitely generated cancellative semigroup of subexponential growth whose group of fractions is elementary amenable has polynomial growth, so the answer to a question of Grigorchuk is negative in this class.
    The key algebraic step is that, for $G/N$ nilpotent, finite generation of $N[G,G]$ implies finite generation of $N$.
    Thus the Bieri--Neumann--Strebel criterion extends to nilpotent quotients.
    This gives finite generation at every level of the lower central series and the Johnson filtration for Torelli groups of genus at least four and for the free group Torelli groups of rank at least four.
\end{abstract}

\maketitle

\section{Introduction}

A finitely generated elementary amenable group either is virtually nilpotent or contains a free semigroup on two generators.
This is due to Rosenblatt \cite{Ro1974} for solvable groups and to Chou \cite[Theorem~3.2$'$]{Ch1980} in general.
Suppose now that the group is generated, as a group, by a subset $A$, and that we may multiply elements of $A$ but not invert them.
Must the free semigroup already be visible among these products, and how long are its generators?
The absence of free semigroups does not pass in general from the semigroup generated by $A$ to the group.
Ivanov and Storozhev \cite{IvSt2005} constructed a finitely generated group with a nonabelian free subgroup which is generated by a subsemigroup satisfying a nontrivial semigroup identity.

A \emph{positive word of length $n$} in $A$ is a product $a_1\cdots a_n$ with $a_i\in A$ and $n\ge1$.
A \emph{free pair} consists of two elements $p,q$ of a group such that distinct nonempty words in the letters $p,q$ have distinct values.
We say that $A$ \emph{generates $G$ as a group} if no proper subgroup contains $A$.
The set $A$ may be infinite and need not contain the inverses of its elements.

\begin{theorem}\label{th:three}
    Let $G$ be a finitely generated group whose commutator subgroup is not finitely generated.
    If $A$ generates $G$ as a group, then there are $a,b\in A$ such that $a,a^2b$ form a free pair.
    If $A=A^{-1}$, there are $a,b\in A$ such that $a,ab$ form a free pair.
\end{theorem}

The maximum word lengths $3$ and $2$ are both best possible, even for the same group (Example~\ref{ex:sharp}).
Keeping track of the two individual lengths gives sharp growth bounds (Theorem~\ref{th:rates}).

\begin{theorem}\label{th:eg}
    Let $G$ be a finitely generated elementary amenable group which is not virtually nilpotent.
    There is a number $L=L(G)$ such that for every $A$ generating $G$ as a group there is a free pair of positive words of length at most $L$ in $A$.
\end{theorem}

For symmetric $A$ this is a theorem of Breuillard \cite[Theorem~1.3]{Br2007}, who derived it from the work of Osin \cite{Os2004E} on uniform exponential growth.
For an extension of an infinitely generated group by an $r$-step nilpotent group \cite[Proposition~6.2]{Br2007} gives a bound exponential in $r$, whereas Theorems~\ref{th:three} and~\ref{th:kernel} give $2$ for symmetric alphabets and $3$ for arbitrary alphabets, independently of $r$.
There is no universal constant in Theorem~\ref{th:eg}, by \cite[Theorem~1.7]{Br2007}.

The next statement concerns arbitrary groups.
It is a counterpart for positive words of a theorem of Osin \cite[Theorem~2.2]{Os2004E} on groups of zero entropy, which in turn extends a theorem of Rosset \cite{Rs1976}.

\begin{theorem}\label{th:quot}
    Let $G$ be a finitely generated group.
    Suppose that for every $n$ there is a set $A_n$ generating $G$ as a group for which no two positive words of length at most $n$ form a free pair.
    If $N$ is a normal subgroup of $G$ and $G/N$ is elementary amenable, then $G/N$ is virtually nilpotent and $N$ is finitely generated.
\end{theorem}

The hypothesis holds, with all $A_n$ equal to $P$, if $G$ is generated as a group by a semigroup $P$ containing no free pair.
Theorem~\ref{th:quot} applies in particular to groups of fractions of cancellative semigroups.
A cancellative semigroup $S$ without free pairs satisfies the Ore condition on both sides, so it embeds in its group of fractions $G=S^{-1}S=SS^{-1}$.
Indeed, a relation on $a,b\in S$ gives a relation between different words of equal length by the argument of Lemma~\ref{lem:equal}, which uses only cancellation for this step.
After cancellation of a common prefix and, if needed, appending a letter, this gives $aS\cap bS\ne\emptyset$.
The reverse argument gives $Sa\cap Sb\ne\emptyset$.
Grigorchuk \cite[Problem~5]{Gr2026Gap} asks (a) whether there is a cancellative semigroup $S$ of subexponential growth such that $G$ has growth strictly larger than that of $S$, and (b) whether $G$ can have exponential growth.

\begin{corollary}\label{co:semigroup}
    Let $S$ be a finitely generated cancellative semigroup whose group of fractions $G$ exists and is elementary amenable.
    Either $S$ contains a free pair and has exponential growth, or $G$ is virtually nilpotent and both $S$ and $G$ have polynomial growth, of the same degree.
    In particular, the answer to both parts of Grigorchuk's question is negative in this class.
\end{corollary}

An affirmative answer to part (b), without restriction on the group, has been announced in \cite{Nil2026} together with a computer formalization.
We have not checked that construction and do not use it.
If it is correct, then Theorem~\ref{th:quot} applies to its group of fractions.
That group is not elementary amenable, and all its elementary amenable quotients are virtually nilpotent with finitely generated kernels.
For groups without free pairs, rather than semigroups, similar statements can be found in \cite[Theorem~2.5]{Gr2026Gap}.

We prove Theorem~\ref{th:three} by separating two translates of a ray in the Cayley graph at a suitable height.
The height is given by a character outside the Bieri--Neumann--Strebel invariant $\Sigma^1(G)$ \cite{BNS1987}.
To pass from the commutator subgroup to kernels of nilpotent quotients we use the following result.

\begin{theorem}\label{th:kernel}
    Let $G$ be a finitely generated group and let $N$ be a normal subgroup such that $G/N$ is nilpotent.
    The following are equivalent.
    \begin{enumerate}
        \item $N$ is finitely generated.
        \item $N[G,G]$ is finitely generated.
        \item Every nonzero homomorphism $\chi:G\to\R$ vanishing on $N$ represents a point of $\Sigma^1(G)$.
    \end{enumerate}
    The implication (2) $\Rightarrow$ (1) holds even without finite generation of $G$.
    If both $G$ and $[G,G]$ are finitely generated, then so is every subgroup of $G$ containing a term of the lower central series of $G$.
\end{theorem}

The equivalence of (2) and (3) is the classical abelian criterion applied to $NG'$, where $G'=[G,G]$.
Klinge \cite[Theorems~4.4 and~5.3]{Kl2023} characterized (1) by coarse connectivity for full archimedean partial orders, which can involve characters of subgroups.
According to Theorem~\ref{th:kernel} the characters of $G$ itself suffice.
Nilpotency cannot be weakened to solvability, see Remark~\ref{re:solvable}.

Theorem~\ref{th:kernel} has a consequence for Torelli groups.
For $b\in\{0,1\}$ let $\Tor_g^b$ be the Torelli group of a compact oriented surface of genus $g$ with $b$ boundary components.
Write $\gamma_1G=G$ and $\gamma_{k+1}G=[\gamma_kG,G]$.
For the surface group $\pi$, let $\J_g^b(k)$ be the kernel of the mapping class group action on $\pi/\gamma_{k+1}\pi$, taken in the outer automorphism group for $b=0$ and in the automorphism group with a boundary base point for $b=1$.
Let $\IA_n$ be the kernel of the action of $\Aut(F_n)$ on the abelianization of the free group $F_n$, and let $\J\!\IA_n(k)$ be the kernel of the action on $F_n/\gamma_{k+1}F_n$.

\begin{corollary}\label{co:torelli}
    Let $g\ge4$, $b\in\{0,1\}$ and $n\ge4$.
    For every $k\ge1$ each subgroup of $\Tor_g^b$ containing $\gamma_k\Tor_g^b$ is finitely generated, and so is each subgroup of $\IA_n$ containing $\gamma_k\IA_n$.
    In particular, $\J_g^b(k)$ and $\J\!\IA_n(k)$ are finitely generated for all $k$.
\end{corollary}

For $k\ge3$ this was proved by Church, Ershov and Putman \cite[Theorems~B--E]{CEP2022} in the ranges $g\ge2k-1$ for $\Tor_g^b$, $n\ge4k-3$ for $\gamma_k\IA_n$ and $n\ge2k+3$ for $\J\!\IA_n(k)$.
The input for the corollary is the case $k=2$, which is due to Ershov and He \cite{EH2018} and to the same three authors.
In a preprint, Bayramov and Bogachev \cite[Theorems~A, B and~E]{BaBo2026} report that $[\Tor_3^b,\Tor_3^b]$ and $[\IA_3,\IA_3]$ are finitely generated, and give finite generation for the terms $k=3,4$ for $\Tor_g^b$ with $g\ge3$.
With their result as input, Corollary~\ref{co:torelli} extends to $g=3$ and $n=3$ for all $k$.

We end the introduction with the quantitative consequence of the prescribed pairs.
For a finite set $A$ generating $G$ as a group, write $\beta_A(n)$ for the number of elements represented by nonempty positive words in $A$ of length at most $n$.
Put
$$
    \omega_+(A)=\lim_{n\to\infty}(1+\beta_A(n))^{1/n}.
$$
The limit exists by submultiplicativity, since a word of length at most $m+n$ is either of length at most $m$ or splits into nonempty words of lengths at most $m$ and $n$.

\begin{theorem}\label{th:rates}
    Suppose that $G'$ is not finitely generated.
    Then $\omega_+(A)\ge\rho$, where $\rho$ is the positive root of $x^3-x^2-1$.
    If $A=A^{-1}$, then $\omega_+(A)\ge\varphi=(1+\sqrt5)/2$.
    Both minima are attained in the lamplighter group $(\Z/2\Z)\wr\Z$.
\end{theorem}

Bucher and Talambutsa \cite[Theorem~1]{BuTa2017} determined the minimum for this group with the usual symmetric word metric.
The smaller rate $\rho$ is attained when the only permitted letters are a shift and a switch followed by a reverse shift.

Section~\ref{sec:kernel} proves Theorem~\ref{th:kernel} and Corollary~\ref{co:torelli}.
Section~\ref{sec:three} gives the free pairs and computes the sharp rates.
Section~\ref{sec:poly} treats virtually polycyclic groups, and Section~\ref{sec:eg} deduces the remaining results.
We use the convention $[x,y]=xyx^{-1}y^{-1}$.

\section{Kernels of nilpotent quotients}\label{sec:kernel}

We first remove a cyclic factor.
All word lengths in the next lemma are taken over a fixed finite alphabet, which need not generate the ambient group.

\begin{lemma}\label{lem:central}
    Let $N$ be a normal subgroup of a group $G$, let $c\in G$ be central modulo $N$ and suppose that $H=N\langle c\rangle$ is finitely generated.
    Suppose there are a finite symmetric set $F\subset G$, integers $r_n\to\infty$ and words $w_n$ over $F$ of lengths $\ell_n$ such that
    $
        w_n N=c^{r_n}N,\qquad \ell_n/r_n\to0.
    $
    Then $N$ is finitely generated.
\end{lemma}

\begin{proof}
    There is a finitely generated subgroup $P\le N$ containing $N\cap\langle c\rangle$ such that $H=\langle P,c\rangle$.
    Indeed, write each member of a finite generating set of $H$ as $uc^j$ with $u\in N$ and take the finitely many $u$ together with a generator of the cyclic intersection.
    Put
    $$
        B_i=\langle c^jPc^{-j}:|j|\le i\rangle,\qquad i\ge0.
    $$
    These finitely generated subgroups increase to $N$.
    In fact their union $J$ is normalized by $c$, so $H=J\langle c\rangle$ and $N=J(N\cap\langle c\rangle)=J$.

    There is a constant $C\in\mathbb N$ such that
    \begin{equation}\label{eq:shift}
        xB_ix^{-1}\le B_{i+C}\qquad(x\in F,\ i\ge0).
    \end{equation}
    Choose $C$ so that $B_C$ contains $xPx^{-1}$ and $[x,t]$ for all $x\in F$ and $t=c^{\pm1}$.
    Such a choice is possible by finite generation of $P$ and centrality modulo $N$.
    The inclusions $tB_it^{-1}\le B_{i+1}$ and the identity $xt=[x,t]tx$ now give
    $$
        xt^jPt^{-j}x^{-1}\le B_{j+C}\qquad(j\ge0)
    $$
    by induction on $j$ for both choices of $t$.
    This proves \eqref{eq:shift}.

    Choose a word $w$ of length $\ell$ over $F$ with $wN=c^rN$ and $d=C\ell<r$.
    Both $w$ and $w^{-1}$ carry $B_i$ by conjugation into $B_{i+d}$.
    Fix $i\ge r$ so large that $c^rw^{-1},c^{-r}w\in B_i$.
    It follows that
    $$
        t^rB_it^{-r}\le B_{i+d}\qquad(t=c^{\pm1}).
    $$
    Since $0\le i+d+1-r\le i$, this puts both outer conjugates $t^{i+d+1}Pt^{-(i+d+1)}$ in $B_{i+d}$.
    Thus $B_{i+d+1}=B_{i+d}$.
    The latter group is normalized by $c$ and contains $P$, so it equals $N$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:kernel}]
    The equivalence of (2) and (3) follows from \cite[Theorem~B1]{BNS1987} in its Cayley graph form \cite[Theorem~A4.1]{St2013Sigma}, since a homomorphism to $\R$ vanishes on $N$ if and only if it vanishes on $NG'$.
    Subgroups of finitely generated nilpotent groups are finitely generated.
    So (1) implies (2), because $NG'/N$ is finitely generated.

    Assume (2), now allowing arbitrary $G$, let $Q=G/N$ have class at most $s\ge1$ and put $H_j=N\gamma_j(G)$.
    Thus $H_2$ is finitely generated and $H_{s+1}=N$.
    Suppose that $2\le j\le s$ and that $H_j$ is finitely generated.
    The quotient $H_j/H_{j+1}\cong\gamma_j(Q)/\gamma_{j+1}(Q)$ is central in $G/H_{j+1}$ and is generated by the images of commutators $[a,b]$ with $a\in\gamma_{j-1}(G)$ and $b\in G$.
    Since $H_j$ is finitely generated, finitely many of them suffice.
    Denote them by $z_l=[a_l,b_l]$, $1\le l\le m$.
    Let $K_l=H_{j+1}\langle z_1,\ldots,z_l\rangle$.
    This is a normal subgroup of $G$, with $K_m=H_j$ and $K_0=H_{j+1}$.
    We show that if $K_l$ is finitely generated, then so is $K_{l-1}$.
    In $G/K_{l-1}$ the image $\bar z$ of $z_l$ is central.
    Moving one power past the other therefore gives
    $$
        \bar z^{\,n^2}=[\bar a_l^{\,n},\bar b_l^{\,n}].
    $$
    The right side uses at most $4n$ letters from $\{a_l^{\pm1},b_l^{\pm1}\}$ modulo $K_{l-1}$.
    Apply Lemma~\ref{lem:central} with $N=K_{l-1}$, $H=K_l$ and $c=z_l$, regardless of the order of $\bar z$.
    After finitely many steps we arrive at $N$.

    For the last statement, let $K\ge\gamma_k(G)$ be a subgroup.
    For $k=1$ the result is immediate.
    For $k\ge2$ apply (2) $\Rightarrow$ (1) with $N=\gamma_k(G)$, since $NG'=G'$ and $G/N$ is nilpotent.
    The group $K/\gamma_k(G)$ is a subgroup of a finitely generated nilpotent group, so $K$ is finitely generated.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{co:torelli}]
    The groups $\Tor_g^b$ and $\IA_n$ are finitely generated in the given ranges, by theorems of Johnson and Magnus recalled in \cite[\S1]{CEP2022}.
    Their commutator subgroups are finitely generated for $g\ge4$ by \cite[Theorem~A]{CEP2022} and for $n\ge4$ by \cite[Theorem~1.1]{EH2018}.
    Apply the last assertion of Theorem~\ref{th:kernel}.
    For the Johnson filtrations use the inclusions $\gamma_k\Tor_g^b\le\J_g^b(k)$ and $\gamma_k\IA_n\le\J\!\IA_n(k)$ from \cite[\S1]{CEP2022}.
    No equality of the filtrations is required.
\end{proof}

\begin{remark}\label{re:solvable}
    Take $F_2=\langle x,y\rangle$ and form $G=F_2\rtimes\Z$ using the automorphism $x\mapsto xy$, $y\mapsto x$.
    In the abelianization the relations $x=xy$ and $y=x$ kill both generators of $F_2$, so $G'=F_2$.
    But $N=G''=F_2'$ is not finitely generated.
    Indeed the covering graph of the two-petalled rose for $F_2'$ is the square grid, which contains infinitely many disjoint independent cycles.
    Thus $G/N$ is metabelian and $NG'=G'$ is finitely generated.
\end{remark}

\section{Separation of rays and short free pairs}\label{sec:three}

For comparing words we use the following observation several times.

\begin{lemma}\label{lem:equal}
    Let $p,q$ be elements of a group.
    If two distinct nonempty words in the letters $p,q$ have equal values, then there are two distinct words of the same length with equal values, which moreover begin with different letters.
    A pair $p,q$ is free if and only if $p^{-1},q^{-1}$ is free.
\end{lemma}

\begin{proof}
    If the two words have equal lengths, cancel their longest common prefix.
    Otherwise let $U\ne V$ have equal values and $|U|<|V|$.
    Let $x$ be the letter different from the letter of $V$ in position $|U|+1$.
    The words $UxV$ and $VxU$ have equal values and lengths, and they differ in position $|U|+1$.
    Now cancel the longest common prefix.
    The second statement follows by reversing words.
\end{proof}

Let $X$ be a finite set generating $G$ as a group.
The Cayley graph $\Gamma_X$ has vertex set $G$ and undirected edges joining $g$ to $gx$ for $x\in X$, so $G$ acts on it from the left.
For a nonzero homomorphism $\chi:G\to\R$ let $\Gamma_{X,\chi}$ be the full subgraph on $\{g:\chi(g)\ge0\}$.
By definition, $\chi$ represents a point of $\Sigma^1(G)$ if this graph is connected.
This condition is independent of the generating set \cite[Theorem~A2.3]{St2013Sigma}.
We recall the direction of the abelian criterion that produces the character, including a proof for completeness (compare \cite[\S A4.2]{St2013Sigma}).

\begin{proposition}\label{pr:bns}
    If $\Gamma_{X,\chi}$ is connected for every nonzero $\chi:G\to\R$, then $G'$ is finitely generated.
\end{proposition}

\begin{proof}
    Let $\theta:G\to V=(G/G')\otimes\R$ be the natural map, whose image is a lattice in $V$, and let $K=\ker\theta$.
    Since $K/G'$ is finite, it suffices to show that $K$ is finitely generated.
    If $V=0$, then $K=G$ and there is nothing to prove.
    Fix a Euclidean norm on $V$ and identify $\chi$ in the unit sphere with a unit vector, so that $\chi(g)=\langle\chi,\theta(g)\rangle$.
    Put $Y=X\cup X^{-1}$.

    Fix $\chi$ and choose $t\in Y$ with $\chi(t)>0$.
    Let $y,z\in Y$ satisfy $\chi(y),\chi(z)\ge0$.
    There is a path from $y$ to $z$ passing through $yt$ and $zt$, on which $\chi\ge\chi(t)>0$ except possibly at the two ends.
    Indeed, by translation the full subgraph on $\{g:\chi(g)\ge r\}$ is connected for each $r\in\chi(G)$, and we use it for $r=\min(\chi(yt),\chi(zt))$.
    Fix such a path for each pair $y,z$.
    For $\chi'$ close to $\chi$ the values of $\chi'$ on interior vertices exceed $\chi(t)/2$, and if $\chi'(y)\ge0$ for some $y\in Y$, then also $\chi(y)\ge0$.
    By compactness of the sphere there are finitely many paths and numbers $\delta,D>0$ with the following property.
    For every unit $\chi$ and all $y,z\in Y$ with $\chi(y),\chi(z)\ge0$ one of the paths joins $y$ to $z$ and all its interior vertices $v$ satisfy $\chi(v)\ge\delta$ and $\|\theta(v)\|\le D$.

    Choose $R>D^2/(2\delta)$.
    We claim that any two elements of $\Theta=\{g:\|\theta(g)\|\le R\}$ are joined by a path within $\Theta$.
    Take any path joining them, let $\varrho$ be the maximum of $\|\theta\|$ on it and suppose that $\varrho>R$.
    Let $g$ be a vertex at which the maximum is attained, with neighbors $gy$ and $gz$ on the path.
    Put $\chi=-\theta(g)/\varrho$.
    From $\|\theta(gy)\|\le\varrho$ we get $\chi(y)\ge\|\theta(y)\|^2/(2\varrho)\ge0$, and similarly for $z$.
    Replace $g$ by the translate by $g$ of the path from $y$ to $z$ chosen above.
    For its interior vertices $gv$ we have
    $$
        \|\theta(gv)\|^2=\varrho^2-2\varrho\chi(v)+\|\theta(v)\|^2\le\varrho^2-2\varrho\delta+D^2<\varrho^2 .
    $$
    Thus the number of vertices with $\|\theta\|=\varrho$ decreases.
    Since $\theta(G)$ is discrete, finitely many replacements lead to a path within $\Theta$.

    The group $K$ acts freely on the connected full subgraph spanned by $\Theta$.
    This graph has finite valency, and it has finitely many orbits of vertices since $\theta(G)$ has finitely many points in the ball of radius $R$.
    Hence $K$ is finitely generated.
\end{proof}

Fix such a character $\chi$ with $\Gamma_{X,\chi}$ disconnected.
Choose $p\in X\cup X^{-1}$ with $\chi(p)>0$.
For $g\in G$ and $r\in\R$ write $\level r g$ if, for some $n\ge0$, there is a path from $p^n$ to $gp^n$ staying at height $\chi\ge r$.
Both rays ascend along edges, so any larger $n$ works as well.
Left translation and concatenation give
\begin{equation}\label{eq:rays}
    \begin{aligned}
        \level r g,\ \level s h &\ \Longrightarrow\ \level{\min\{r,\chi(g)+s\}}{gh},\\
        \level r g &\ \Longrightarrow\ \level{r-\chi(g)}{g^{-1}}.
    \end{aligned}
\end{equation}
For the first implication choose a common $n$ and translate the second path by $g$.
For the second, translate the reversed path by $g^{-1}$.

Consequently $D=\{g:\level r g\text{ for every }r\}$ is a subgroup containing $p$.
It is proper.
Indeed, if $\chi(g)\ge0$ and $g\in D$, the path given by $\level 0 g$ together with the initial segments of the two rays joins $1$ to $g$ in $\Gamma_{X,\chi}$.

\begin{lemma}\label{lem:pingpong}
    If $q\notin D$ and $\chi(q)>0$, then $p,q$ form a free pair.
\end{lemma}

\begin{proof}
    Put $\delta=\min\{\chi(p),\chi(q)\}>0$.
    There is an $r$ with $\level r q$ but not $\level{r+\delta}q$.
    Indeed, any path from $1$ to $q$ gives a starting level, and the property must fail after finitely many increments of $\delta$, since $q\notin D$.
    No discreteness of $\chi(G)$ is needed.

    By \eqref{eq:rays} every word $w$ in $p,q$, including the empty word, satisfies $\level r w$.
    Thus $\level{r+\delta}{pw}$ holds since $p\in D$.
    On the other hand $\level{r+\delta}{qw}$ would imply $\level{r+\delta}q$ by multiplying by $w^{-1}$ and using $\level{r-\chi(w)}{w^{-1}}$ in \eqref{eq:rays}.
    The first letter is therefore determined by the value of the word.
    Lemma~\ref{lem:equal} proves freeness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:three}]
    Choose a finite $X\subset A$ generating $G$ as a group, symmetric when $A$ is symmetric.
    By Proposition~\ref{pr:bns} some nonzero $\chi$ has $\Gamma_{X,\chi}$ disconnected.
    Choose $a\in X$ maximizing $|\chi(a)|$, let $\varepsilon$ be the sign of $\chi(a)$ and use $p=a^\varepsilon$ in the construction above.
    Since $D$ is proper, some $b\in X$ lies outside $D$.
    Then $q=(a^2b)^\varepsilon$ also lies outside $D$, and
    $$
        \chi(q)=2|\chi(a)|+\varepsilon\chi(b)\ge|\chi(a)|>0.
    $$
    Lemmas~\ref{lem:pingpong} and~\ref{lem:equal} give the required pair $a,a^2b$.

    If $X$ is symmetric, choose $a$ of positive height and use $p=a$.
    Replacing $b\notin D$ by its inverse if necessary gives $\chi(b)\ge0$.
    Now $ab\notin D$ and $\chi(ab)>0$, so $a,ab$ form a free pair.
\end{proof}

\begin{example}\label{ex:sharp}
    Let $G=(\bigoplus_{\Z}\Z/2\Z)\rtimes\langle t\rangle$ be the lamplighter group, where $t$ shifts the coordinates, and let $x$ be the generator of the copy of $\Z/2\Z$ with index $0$.
    The commutator subgroup lies in the elementary abelian base and contains the independent elements $[t,t^{2j}xt^{-2j}]$ for $j\ge0$, supported on disjoint pairs of coordinates.
    Thus it is not finitely generated.
    The set $A=\{a,b\}$ with $a=t$ and $b=xt^{-1}$ generates $G$ as a group.
    No two positive words of length at most $2$ in $A$ form a free pair.
    Indeed, let $\chi:G\to\Z$ be the homomorphism with $\chi(t)=1$ and torsion kernel of exponent $2$.
    The words are $a,a^2$ with $\chi>0$, $b,b^2$ with $\chi<0$, and $ab,ba$ in the kernel.
    Elements of finite order do not belong to free pairs, and neither do two commuting elements.
    If $\chi(p)>0>\chi(q)$, then some word $w$ in $p,q$ with both letters occurring lies in the kernel of $\chi$.
    Thus $w^2=w^4$ and $p,q$ is not free.
    For the symmetric alphabet $\{t,t^{-1},x\}$ no two single letters form a free pair, since $x^2=1$ and the other letters commute.
\end{example}

We now count the words in the prescribed pairs.
The upper bound in the nonsymmetric example also accounts for words that travel outside the interval between their endpoints.

\begin{proof}[Proof of Theorem~\ref{th:rates}]
    Give two letters costs $1$ and $d$, where $d=3$ or $2$.
    Let $u_d(n)$ count abstract words of cost exactly $n$, with $u_d(0)=1$ and $u_d(n)=0$ for $n<0$.
    For $n\ge1$ we have
    $$
        u_d(n)=u_d(n-1)+u_d(n-d).
    $$
    If $\lambda_d>1$ solves $\lambda_d^{-1}+\lambda_d^{-d}=1$, then $u_d(n)\asymp\lambda_d^n$.
    Indeed, for $n\ge d$ the ratio $u_d(n)/\lambda_d^n$ is a convex combination of two earlier ratios, and the first $d$ ratios are positive.
    Thus $U_d(n)=\sum_{j=0}^n u_d(j)\asymp\lambda_d^n$.
    Theorem~\ref{th:three} gives $\beta_A(n)\ge U_d(n)-1$ with $d=3$ in general and $d=2$ for symmetric $A$.
    This proves the lower bounds, since $\lambda_3=\rho$ and $\lambda_2=\varphi$.

    Consider the alphabet $A=\{t,xt^{-1}\}$ of Example~\ref{ex:sharp}.
    Read the letters from left to right as steps on $\Z$.
    A right step changes no lamp, and a left step across the edge $[j-1,j]$ toggles the lamp at $j$.
    The endpoint and the parity of the number of left crossings of each edge determine the group element.

    Take a path from $0$ to $m$ and write $k=|m|$.
    Suppose it visits $r$ distinct edges outside the segment joining $0$ to $m$.
    Each such edge costs at least two steps and has at most two possible parities.
    There are $r+1$ ways to split these edges between the two ends of the segment.
    Each of the $k$ edges on the segment costs at least one step.
    If its left-crossing parity differs from that on the monotone path to $m$, it costs at least three, since each additional left crossing is paired with an additional right crossing.
    For fixed sign and $r$, the possible parity strings on the segment, summed over all $k$, are therefore counted from above by $U_3(n-2r)$.
    Including both signs, we obtain
    $$
        \beta_A(n)\le 2\sum_{0\le 2r\le n}(r+1)2^r U_3(n-2r)=O(\rho^n),
    $$
    since $\rho>\sqrt2$.
    This proves sharpness for positive words.

    For $A=\{t,t^{-1},x\}$ the equality $\omega_+(A)=\varphi$ is the standard-generator case of \cite[Theorem~1]{BuTa2017}.
\end{proof}

\section{Virtually polycyclic groups}\label{sec:poly}

We first pass to subgroups of finite index without using inverses.

\begin{lemma}\label{lem:index}
    Let $G_0$ be a subgroup of finite index $m$ in $G$ and let $A$ generate $G$ as a group.
    The positive words of length at most $2m-1$ in $A$ which lie in $G_0$ generate $G_0$ as a group.
\end{lemma}

\begin{proof}
    The elements of $A$ permute the finite set $G_0\backslash G$ by right multiplication, and the group generated by these permutations is transitive.
    In a finite permutation group inverses are positive powers.
    Hence for each coset $\kappa$ there are $t_\kappa$ and $s_\kappa$, each trivial or a positive word of length at most $m-1$, with $G_0t_\kappa=\kappa$ and $\kappa s_\kappa=G_0$.
    We take both trivial for $\kappa=G_0$.
    By Schreier's lemma $G_0$ is generated by the elements
    $$
        t_\kappa a\,t_{\kappa a}^{-1}=(t_\kappa a\,s_{\kappa a})(t_{\kappa a}s_{\kappa a})^{-1},
        \qquad a\in A.
    $$
    Both factors on the right are, up to inversion, trivial or positive words of length at most $2m-1$ which lie in $G_0$.
\end{proof}

Let $\Aff(K)$ be the group of maps $w\mapsto\mu w+\beta$ over a field $K$, with $\mu\in K^*$ and $\beta\in K$.

\begin{lemma}\label{lem:affine}
    Suppose that $K$ has characteristic zero and that $\mu$ is algebraic over $\Q$ with a complex conjugate of absolute value at least $2$ or at most $1/2$.
    If $\beta\ne\beta'$, then the maps $w\mapsto\mu w+\beta$ and $w\mapsto\mu w+\beta'$ form a free pair.
\end{lemma}

\begin{proof}
    Passing to inverses if necessary, suppose that a conjugate $\nu$ of $\mu$ has $|\nu|\ge2$.
    By Lemma~\ref{lem:equal} it suffices to compare two distinct words of the same length.
    The difference of their constant terms is $(\beta-\beta')P(\mu)$ with
    $$
        P(z)=\sum_{i=0}^{r}\epsilon_i z^i,\qquad
        \epsilon_i\in\{-1,0,1\},\quad \epsilon_r\ne0.
    $$
    Since $|\nu|^r>\sum_{i<r}|\nu|^i$, we have $P(\nu)\ne0$ and hence $P(\mu)\ne0$.
\end{proof}

\begin{proposition}\label{pr:poly}
    Let $G$ be a virtually polycyclic group which is not virtually nilpotent.
    There is $L$ such that for every $A$ generating $G$ as a group there is a free pair of positive words of length at most $L$ in $A$.
\end{proposition}

\begin{proof}
    We use the affine reduction of Breuillard \cite[Theorem~1.6 and Proposition~4.1]{Br2007}.
    Choose a polycyclic subgroup $G_1$ of finite index in $G$.
    By the ascending chain condition we may choose a normal subgroup of $G_1$ maximal among those whose quotient is not virtually nilpotent.
    Then every proper quotient of the resulting group $Q$ is virtually nilpotent.
    By the cited theorem $Q$ has a metabelian subgroup of finite index.
    By the cited proposition this subgroup has an affine image which is still not virtually nilpotent.
    Taking the preimage of the metabelian subgroup in $G_1$ gives a subgroup $M$ of finite index in $G$ and a homomorphism
    $$
        \theta:M\to\Aff(K),\qquad \theta(g)(w)=\lambda(g)w+\beta(g)
    $$
    with image not virtually nilpotent.
    It suffices to work in $M$ by Lemma~\ref{lem:index}.

    Since $\theta(\ker\lambda)$ consists of translations and $\theta(M)$ is not virtually abelian, $\lambda(M)$ is infinite.
    As $\theta(M)$ is nonabelian, its subgroup of translations is nontrivial.
    This subgroup is finitely generated, being a subgroup of a polycyclic group.
    It cannot be finite, since conjugating any nonzero translation multiplies its translation vector by all members of $\lambda(M)$.
    Thus $K$ has characteristic zero and the translation subgroup is free abelian of finite rank.
    Conjugation by $\theta(g)$ acts on it by the scalar $\lambda(g)$.
    Applying the characteristic polynomial of this integral automorphism to a nonzero translation vector shows that $\lambda(g)$ is an algebraic unit.

    Since $M$ is finitely generated, all the multipliers lie in a fixed number field $k\subset K$.
    Put $\|\xi\|=\max_{\sigma:k\to\C}|\sigma(\xi)|$.
    There are only finitely many algebraic integers in $k$ with $\|\xi\|\le2$, since the degrees and coefficients of their minimal polynomials are bounded.
    In particular, the powers of a nonzero algebraic integer with $\|\xi\|\le1$ must repeat.
    Thus there is $\delta>1$ such that $\|\lambda(g)\|\ge\delta$ whenever $\lambda(g)$ is not a root of unity.
    Fix $l\ge1$ with $\delta^l\ge4$.

    Let $A$ generate $M$ as a group.
    The group $\lambda(M)$ is infinite, and $k$ contains finitely many roots of unity.
    So there is $a\in A$ for which $\lambda(a)$ is not a root of unity.
    The map $\theta(a)$ has a unique fixed point.
    Some $b\in A$ does not commute with $a$ under $\theta$, since otherwise all of $\theta(M)$ would fix that point, whereas $\theta(M')$ contains a nontrivial translation.
    Choose $\sigma$ with $|\sigma\lambda(a)|\ge\delta$.
    The absolute values of $\sigma\lambda(a^lb)$ and $\sigma\lambda(a^{2l}b)$ differ by a factor at least $4$, so for some $j\in\{l,2l\}$ the number $\mu=\sigma\lambda(a^jb)$ satisfies $|\mu|\ge2$ or $|\mu|\le1/2$.
    Put $p=a^jb$ and $q=ba^j$.
    The maps $\theta(p)$ and $\theta(q)$ have the same linear part.
    They are different, because $\theta(a^j)$ has the same unique fixed point as $\theta(a)$, and $\theta(b)$ would fix it if it commuted with $\theta(a^j)$.
    But then $\theta(b)$ would commute with $\theta(a)$.
    By Lemma~\ref{lem:affine} the images of $p$ and $q$ form a free pair, so $p,q$ is a free pair.
    The lengths in $M$ are at most $2l+1$, giving $L=(2[G:M]-1)(2l+1)$ for $G$.
\end{proof}

\section{Elementary amenable groups and semigroups}\label{sec:eg}

The class of elementary amenable groups is the smallest class containing all finite and all abelian groups and closed under subgroups, quotients, extensions and directed unions.
We use its description by Chou \cite{Ch1980} in the form given by Osin \cite[Theorem~2.1]{Os2002}.
Let $\mathcal E_0$ consist of trivial groups.
For a successor ordinal, $\mathcal E_{\alpha+1}$ consists of directed unions of groups from $\mathcal E_\alpha$ and of extensions of groups from $\mathcal E_\alpha$ by finite or abelian quotients.
At limit ordinals we take unions.
Each $\mathcal E_\alpha$ is closed under subgroups and quotients, and every elementary amenable group belongs to some $\mathcal E_\alpha$.
Let $\alpha(K)$ be the least $\alpha$ with $K\in\mathcal E_\alpha$.

\begin{lemma}\label{lem:descent}
    Let $G$ be a finitely generated elementary amenable group which is not virtually nilpotent.
    Then $G$ has a normal subgroup $N$ for which one of the following holds.
    \begin{enumerate}
        \item $G/N$ is virtually nilpotent and $N$ is not finitely generated.
        \item $G/N$ is virtually polycyclic and not virtually nilpotent.
    \end{enumerate}
\end{lemma}

\begin{proof}
    This is close to \cite[Proposition~3.1]{Os2004E}.
    Among the normal subgroups $K$ of $G$ with $G/K$ virtually nilpotent choose one with the least $\alpha(K)$.
    If $K$ is not finitely generated, we have (1).
    Suppose that $K$ is finitely generated.
    It is nontrivial, since $G$ is not virtually nilpotent.
    The ordinal $\alpha(K)$ is a successor $\alpha+1$, and $K$ is not a directed union of groups from $\mathcal E_\alpha$, because it would be equal to one of them.
    So $K$ has a normal subgroup $D\in\mathcal E_\alpha$ with $K/D$ finite or abelian.
    Let $N$ be the intersection of all conjugates of $D$ in $G$.
    Then $N\in\mathcal E_\alpha$, and $G/N$ is not virtually nilpotent by the choice of $K$.
    If $K/D$ is finite, then $D$ has finitely many conjugates, as $K$ has finitely many subgroups of a given finite index, and $K/N$ is finite.
    If $K/D$ is abelian, then $K'\le N$ and $K/N$ is a finitely generated abelian group.
    In both cases $G/N$ is an extension of a virtually polycyclic group by a finitely generated virtually nilpotent group, so it is virtually polycyclic and (2) holds.
\end{proof}

\begin{proposition}\label{pr:vn}
    Let $G$ be a finitely generated group with a normal subgroup $N$ which is not finitely generated and such that $G/N$ has a nilpotent subgroup of index $m$.
    If $A$ generates $G$ as a group, then there is a free pair of positive words of length at most $3(2m-1)$ in $A$.
\end{proposition}

\begin{proof}
    Let $G_0\ge N$ be the subgroup of index $m$ with $G_0/N$ nilpotent.
    It is finitely generated, and by Theorem~\ref{th:kernel} the subgroup $NG_0'$ is not finitely generated.
    The quotient $NG_0'/G_0'$ is a subgroup of a finitely generated abelian group, so $G_0'$ is not finitely generated.
    Apply Theorem~\ref{th:three} to $G_0$ and to the generating set from Lemma~\ref{lem:index}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:eg}]
    Choose $N$ as in Lemma~\ref{lem:descent}.
    In case (1) use Proposition~\ref{pr:vn}.
    In case (2) apply Proposition~\ref{pr:poly} to $G/N$ and to the image of $A$, and lift the free pair to words in $A$.
    Lifts of a free pair form a free pair.
    The bound depends on $G$ and the chosen $N$, but not on $A$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:quot}]
    The images of the sets $A_n$ in $G/N$ have the same property as the $A_n$, since a free pair can be lifted.
    By Theorem~\ref{th:eg} the group $G/N$ is virtually nilpotent.
    By Proposition~\ref{pr:vn} the group $N$ is finitely generated.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{co:semigroup}]
    The semigroup $S$ generates $G$ as a group.
    If $S$ contains a free pair, take $l$ bounding both word lengths in a fixed generating set of $S$.
    Then $S$ has at least $2^{\lfloor n/l\rfloor}$ elements of length at most $n$ for $n\ge l$.
    If there is no free pair, $G$ is virtually nilpotent by Theorem~\ref{th:quot} with $N=1$, and $G$ has polynomial growth.
    So $S$ has polynomially bounded growth, and its degree is that of $G$ by Grigorchuk's theorem \cite{Gr1988} as recalled in \cite[pp.~6--7]{Gr2026Gap}.
    For a uniform lower bound see \cite[Remark~2]{Tr2003}, and for the asymptotics \cite[Theorem~1.1]{Bor2026}.
    Finally, a semigroup of subexponential growth contains no free pair.
\end{proof}

For an elementary amenable group $G$ which is not virtually nilpotent, Theorem~\ref{th:eg} gives $\beta_A(n)\ge2^{\lfloor n/L\rfloor}$ for every finite $A$ generating $G$ as a group and every $n\ge L(G)$.

\begin{remark}
    The group of Ivanov and Storozhev mentioned in the introduction shows that Theorem~\ref{th:quot} has no analogue in which $G/N$ is an arbitrary group and the conclusion is that $G/N$ contains no free pair.
    The conclusion about $N$ is also of a special nature.
    It says nothing about free pairs in $N$, since the semigroup generated by $A$ may meet $N$ trivially.
\end{remark}

\section*{Formal verification}

The file \texttt{anc/E005FreePairs.lean} was checked with Lean 4.36.0.
The accompanying Lake configuration specifies the exact revision of Mathlib.

In the namespace \texttt{KernelDescent}, \texttt{removeCommutator} proves the central commutator case of Lemma~\ref{lem:central} used here, including finite cyclic factors.
The theorem \texttt{kernelDescent} proves (2) $\Rightarrow$ (1) without finite generation of $G$.
The theorems \texttt{kernelIff} and \texttt{containingTerm} prove the equivalence of (1) and (2) in Theorem~\ref{th:kernel} and its last assertion.
The lower central series starts at index zero in Mathlib.

In the namespace \texttt{ShortPairs}, \texttt{shortPair} and \texttt{symmetricPair} start with a generating set, a character nonzero on some generator and a nonnegative vertex not joined to the identity within the nonnegative subgraph.
They prove injectivity of evaluation on all finite binary words for the pairs in Theorem~\ref{th:three}, using a finite generating subset in the first case.
The formalization does not include the BNS criterion, the input on Torelli groups, the growth estimates or the reductions in Sections~\ref{sec:poly} and~\ref{sec:eg}.

\end{document}